\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={A finite graph with a noncomputable fractional Haemers bound},
pdfauthor={Mack Grenfell},pdfsubject={Graph ranks and computability in characteristic zero. Developed and written with OpenAI Codex under Mack Grenfell's direction. No human mathematical review or peer review.},
linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-3.1ex plus -1ex minus -.2ex}{1.3ex plus .2ex}{\color{coal}\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2.6ex plus -.6ex minus -.2ex}{1ex plus .2ex}{\color{coal}\normalsize\bfseries}}
\makeatother
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\diag}{diag}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N_0}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\hf}{\mathcal H_f}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\halt}{\mathcal K}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries A finite graph with a noncomputable\\fractional Haemers bound\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
We construct a finite simple graph whose fractional Haemers bound over
every field of characteristic zero has the Turing degree of the halting set.
Its Shannon capacity is an explicitly given integer attained in one use.
The construction places a sequence of finite multiplication tables on
grids of increasing size inside one system of matrix equations. A uniform
gap in the rank metric detects which tables admit solutions. Discounting
the rank earned on each grid gives a linear error bound for a single
output, even though the errors in simulating a computation can grow
exponentially with time. This one-sided estimate suffices to pass to a
finite graph by the method of Ganz.\par
\endgroup

\section{The value of one graph}
For a finite simple graph $G$ and field $k$, an $r$-block fitting matrix
has one block row and column per vertex, diagonal blocks $I_r$ and
zero blocks in both directions between distinct nonadjacent vertices.
All blocks are $r$ by $r$ over $k$. There is no symmetry requirement. The
fractional Haemers bound is
\[
 \hf(G;k)=\inf_{r\ge1}\ \inf_{M\ \mathrm{fitting\ at\ size}\ r}\frac{\rk M}{r}.
\]
Fix an effective enumeration of machine--input pairs, with halting set
$\halt\subseteq\N$. Access to a real means access to rational approximations
within $2^{-j}$ on request for any $j$.

\begin{theorem}\label{main}
One can construct a finite undirected simple graph $G$, positive integers
$m,A,R$ with $R\ge2$, and a strictly increasing computable sequence of
positive integers $(h_i)_{i\ge0}$ such that for every field $k$ of
characteristic zero
\begin{equation}\label{value}
 \hf(G;k)= A-\frac{1}{2^{10}R}\sum_{i\in\halt}(16R)^{-h_i}.
\end{equation}
In particular this real has Turing degree $\mathbf 0'$. Moreover $G$ has
independence number, Shannon capacity and Lov\'asz number all equal to $m$.
\end{theorem}

The graph stays fixed as the requested precision increases. Indeed,
after removing the integer and the scale in \eqref{value}, each base-$16R$
place contains zero or one. After a given place the remaining tail is at
most $1/(16R-1)$ of its unit. Successive comparisons with half a unit
therefore recover the digit at $h_i$ from any approximation oracle.
Conversely a halting oracle evaluates the sum to any precision by truncation.
In particular the infimum cannot occur at finite block size.

\topic{Context}
A family of instances can have an undecidable comparison problem even
when every individual value is computable. Ganz studies comparison for
directed index coding and the primes at which finite widths attain a
given rate \cite[Theorems 1.4 and 1.5]{prime}. His graph construction
\cite[Theorems A and B]{ganz} realizes, among other values, elements of
a real closed field of infinite transcendence degree. Every element of
that field is computable \cite[Proposition 15.1]{ganz}. The distinction
here is between controlling a rank from both sides for all approximate
solutions and bounding it only from above. We allow solutions that earn
nothing even when the corresponding machine halts. Only a sequence
approaching the supremum needs to collect all available ranks.

\topic{Inputs and proof}
We use the halting reduction of Fu, Yu, Zhang and Zhao
\cite[Theorem 1]{fu} as an external theorem. Section~\ref{gap} converts it
to a uniform rank gap using Bachner's argument \cite{bachner}. We give
the finite matrix and spectral estimates needed for this step.
Sections~\ref{program}--\ref{reward} encode all the resulting instances
in one polynomial system. Section~\ref{graph} adapts the event and
packing method of Ganz \cite[Sections 8--13]{ganz}. We use his Theorems 9.1 and 8.2 as external
results for event encoding and the passage to equal ranks. All constructions are effective in the sense
of terminating algorithms. We give no practical size bound.

\section{A uniform gap for multiplication tables}\label{gap}
For matrices of order $d$ write $\rho(B)=\rk(B)/d$. A table is a finite
list of triples of labels $(a,b,c)$, each requiring $W_aW_b=W_c$.
A label can occur in arbitrarily many triples.

\begin{proposition}\label{table}
From $i$ one can compute a table with labels numbered from zero such
that $W_0=I$, $W_1=-I$ are prescribed. If $i\in\halt$, there is an exact
solution by invertible complex matrices of some positive order.
If $i\notin\halt$, every assignment of invertible complex matrices of a
common positive order respecting the prescriptions has a triple with
\[
                     \rho(W_aW_b-W_c)>\eps,\qquad \eps=10^{-36}.
\]
\end{proposition}

\subsection{The group words}
By \cite[Theorem 1]{fu} compute binary equations in three distinct
variables each. For a halting input there is a finite-dimensional
operator solution. For a nonhalting input the supremum of the success
probabilities of finite-dimensional entangled strategies is at most
$0.9135$. In the game Alice gets an equation and must give a satisfying
assignment, Bob gets a variable of that equation, and their values on
that variable must agree. Our estimates hold for each such question pair.

Use generators $x_j$ for variables and $j_0$ for the sign. Require
all generators to be involutions, $j_0$ to commute with each $x_j$, and
for every equation of parity $b$ on $i_1,i_2,i_3$ require pairwise
commutation of its variables and
\begin{equation}\label{game}
                 x_{i_1}x_{i_2}x_{i_3}=j_0^b .
\end{equation}
Here an involution may be the identity. In the halting case the operator
solution satisfies these relations with $j_0=-I$ in positive dimension.
There is then a finite group $H$ satisfying them with $j_0\ne1$.
Indeed the polynomial equations in entries with $j_0=-I$ have a solution
over $\overline{\Q}$ by the weak Nullstellensatz. In a number field
containing these entries invert a common denominator and reduce modulo
a prime ideal above an odd prime avoiding that denominator. The reduced
matrices remain involutions and $-I$ survives.

For the construction itself take the \emph{free} group $F$ on these
generators, before any relations. In $K[F]$ for $K=\mathbb F_{16}$ take
the $K$-span $V$ of $1$, the generators and their inverses. Write
$x_{ab}(v)=I_3+vE_{ab}$ for elementary matrices, and let $r$ send the
standard basis cyclically from $1$ to $2$ to $3$ to $1$. Following
\cite[Lemma 6.3]{bachner}, put
\[
 P=\langle x_{12}(V),x_{23}(V)\rangle,\qquad
 S_+=PrP,\qquad S=S_+\cup S_+^{-1}.
\]
The entries above the diagonal of $P$ in positions $12,23,13$ range
independently over $V,V,W$, where $W$ is the span of products $VV$.
Indeed commutators supply all $13$ entries. Thus $P$ is finite and all
sets are computable by free reduction. The $31$ entry distinguishes the
two double cosets.

Give each element of $P$ and $S$ a label, using the identity of $P$
as label zero. Pair inverse labels in $S$. Brackets around a product
below denote its single label. Include the words
\begin{align}
 [p_1rp_2^{-1}]\,[p_2rp_3^{-1}]\,[p_3rp_1^{-1}]&=1,
                       &&p_1,p_2,p_3\in P,\label{tri}\\
 p\,s=[ps],\qquad p\,r\,q&=[prq],
                       &&p,q\in P,\ s\in S. \label{average}
\end{align}
For each generator $g$ introduce a label $T_g$ and impose the original
relations, including \eqref{game}, on the $T_g$. Also impose
\begin{align}
 T_g&=w(g)w(-1),& w(a)&=x_{12}(a)x_{21}(-a^{-1})x_{12}(a),\label{word}\\
 x_{21}(v)&=[x_{23}(v),r^{-1}x_{12}(1)r]_{\rm grp},&
 [u,v]_{\rm grp}&=uvu^{-1}v^{-1}.\notag
\end{align}
The second line abbreviates a word on the available labels, since
$r^{-1}x_{12}(1)r=x_{31}(1)$. In the halting case evaluate in the
finite group $\GL_3(K[H])$. Direct multiplication in \eqref{word}
gives $\diag(g,g^{-1},1)=\diag(g,g,1)$ there, so the original relations
hold and $T_{j_0}$ is a nonidentity involution.

Finally put $w_0=T_{j_0}$ and add four fresh labels $a,b,c,z$ with
$z$ numbered one. Require
\begin{equation}\label{enhance}
             a^2=1,\qquad aw_0=b,\qquad ba=c,\qquad cw_0=z .
\end{equation}
In the complex regular representation of the finite group just used,
$w_0$ permutes the basis in two-cycles. Give $a$ diagonal entries $1,-1$
on each such pair. This makes $z=-I$ and proves completeness.

Use inverse labels with product equal to the identity, and successive
prefix products with the same final label for equal words. Empty words
use label zero. This gives a table. Each word equality uses fewer than
40 letters over the two sides, retaining the $T_g$ as separate labels.
Suppose all table errors are at most $\eps$ in normalized rank. Replacing
a formal inverse by the true inverse costs at most $\eps$ by multiplying
its product equation by an inverse. Telescoping prefixes and replacements
costs at most $80\eps$ per equality. Hence all word errors are at most
$\kappa=10^{-32}$ with actual inverses. By \eqref{enhance} and $z=-I$,
\begin{equation}\label{mark}
 1\le 4\kappa+2\rho(T_{j_0}-I),\qquad \rho(T_{j_0}-I)>1/3.
\end{equation}
Here and below labels also denote their assigned matrices when there
is no ambiguity. The estimate follows by replacing both occurrences
of $w_0$ in $aw_0aw_0$ by $I$.

\subsection{The two finite estimates}
The following calculations give the needed parts of Bachner's link and
matrix arguments. First, give $S$ the multigraph with three edges
$\{s,t^{-1}\},\{t,u^{-1}\},\{u,s^{-1}\}$ for each triple $(s,t,u)$
in \eqref{tri}, counting every choice of $p_1,p_2,p_3$. Denote its
random walk by $M$.

\begin{lemma}\label{link}
The uniform measure is stationary and
$\langle f,Mf\rangle\le\frac14\langle f,f\rangle$ for mean-zero $f$.
\end{lemma}
\begin{proof}
We give a Fourier verification of \cite[Lemma 6.3]{bachner} in this
case. Put $A=x_{12}(V)$, $B=x_{23}(V)$. Fixing $p_2=p$ makes the first
edge range over the complete bipartite graph between $Prp^{-1}$ and
$Pr^{-1}p^{-1}$. These sets are indexed respectively by $pA,pB$ since
$P\cap r^{-1}Pr=A$ and $P\cap rPr^{-1}=B$ by inspection of entries.
The other edges repeat this construction. Each coset vertex is thus
replaced by $|P|$ identical vertices, and each edge tripled. This adds
only zero eigenvalues to the walk on the regular incidence graph
$pA\sim pB$.

Writing $p=(a,b,c)$ in coordinates $12,23,13$, the incidence is
$(b,c)\sim(a,c-ab)$. Expand in characters of the additive group $W$.
The constant character gives averaging between the two copies of $V$.
For a nontrivial character $\chi$, the operator from one side to the
other has entries $\chi(-ab)/|V|$ in row $b$, column $a$.
Its product with its adjoint has entries $1/|V|$ when $b-b'$ belongs
to $D=\{v:\chi(av)=1\ \forall a\in V\}$ and zero otherwise, by character
orthogonality. The set $D$ is a proper $K$-subspace, since scalars can
be absorbed in $a$ and the products span $W$. The squared norm is
$|D|/|V|\le1/16$. The constant character also gives the eigenvalue $-1$,
which causes no problem for the upper bound.
\end{proof}

For invertible complex matrices put $\tau=\Tr/d$,
$\|B\|_2^2=\tau(B^*B)$, and
\[
 D_A=(A^*A-I)(A^*A+I)^{-1},\qquad \ell(A)=\|D_A\|_2 .
\]
These defects are Hermitian contractions. We have
$D_{A^{-1}}=-D_{A^*}$ and $\ell(A^{-1})=\ell(A)$.
If $\rho(A-B)\le\kappa$, then $\rho(D_A-D_B)\le2\kappa$
by the resolvent identity. Thus
\begin{equation}\label{continuous}
  \tau|D_A-D_B|\le4\kappa,\qquad
  \|D_A-D_B\|_2\le3\sqrt\kappa .
\end{equation}

\begin{lemma}\label{defect}
For $ABC=I$ we have Bachner's inequality
\begin{equation}\label{bach}
 \sum_{\rm cyc}\tau(D_A D_{B^{-1}})\ \ge\
 \tfrac13\big(\ell(A)^2+\ell(B)^2+\ell(C)^2\big).
\end{equation}
For a product of $m$ invertibles we will use the coarse estimate
\begin{equation}\label{prod}
            \ell(A_1\cdots A_m)^2\le m^2\sum_j\ell(A_j)^2 .
\end{equation}
\end{lemma}
\begin{proof}
For \eqref{bach} we detail \cite[Lemma 5.2 and Proposition 5.3]{bachner}.
Independent unitary changes of basis at the three spaces in the cycle
preserve the expression, since the two defects in each pairing are
conjugated together. By polar decomposition take $A,B$ positive.
Write $X=D_A$, $Y=D_B$, $K_0=I+YX$, $H=\operatorname{Re}K_0$,
where $\operatorname{Re}K_0=(K_0+K_0^*)/2$. Then $0<H<2I$.
For $Z=(X+Y)K_0^{-1}$ one has
$I\pm Z=(I\pm Y)(I\pm X)K_0^{-1}$.
Hence $(I+Z)(I-Z)^{-1}=SBA^2BS^{-1}$ for $S=(I-Y)B$,
using $I+Y=(I-Y)B^2$. Applying the Cayley transform gives
$Z=SD_{AB}S^{-1}$. As $S$ commutes with $Y$,
\[
 \tau(YD_{AB})=\tau(YZ)=1-\tau((I-Y^2)K_0^{-1}).
\]
Interchanging $A,B$ replaces $K_0$ by its adjoint. Both traces on the
left are real. Since $\operatorname{Re}(K_0^{-1})\le H^{-1}$, it follows that
\begin{align*}
 \tau(YD_{AB})+\tau(XD_{BA})
 &\ge 2-\tau((2I-X^2-Y^2)H^{-1})\\
 &=\tau((X+Y)^2H^{-1})\ge\tfrac12\tau((X+Y)^2).
\end{align*}
For the inverse inequality factor $K_0=H^{1/2}(I+iL)H^{1/2}$ with
$L$ Hermitian and use $(I+L^2)^{-1}\le I$. The cyclic sum on the left
of \eqref{bach} equals the last pair of traces minus $\tau(XY)$, hence
is at least $(\ell(A)^2+\ell(B)^2)/2$. Average the three choices of pair.

For \eqref{prod}, let $n_A(t)$ count singular values with
$|\log s|>t$. Intersecting the inverse images of the good right singular
subspaces under the successive suffix products gives a subspace of
codimension at most $\sum_j n_{A_j}(t)$ on which length distortion
lies in $[e^{-mt},e^{mt}]$. More precisely, for the upper bound one
can discard only singular values above $e^t$, and for the lower bound
only those below $e^{-t}$. The min--max principle applied separately
and then added gives $n_{A_1\cdots A_m}(mt)\le\sum_j n_{A_j}(t)$.
Integrating the tail counts against the differential of
$\tanh^2(mt)$ bounds the sum of squared defects of the product by
the sum of $\tanh^2(m|\log s|)$ over all factors. Use
$\tanh(mx)\le m\tanh x$ for $x\ge0$ and divide by $d$.
Bachner's Proposition 3.3 gives a sharper triangle inequality.
\end{proof}

\subsection{From the link average to each generator}
Write $A_s$ for the matrices of $S$. After simultaneous conjugation of
the entire assignment we may assume
$\|\E_s D_{A_s}\|_2\le\kappa$ under uniform measure. Indeed, following
\cite[Proposition 5.5]{bachner}, minimize
$\E_s\log\det(I+A_s^*A_s)$ on the closure of the conjugacy orbit of
the tuple indexed by $S$. Sublevel sets are bounded since each term
controls the largest singular value, and fixed nonzero determinants
preserve invertibility. At a minimum the derivative under conjugation
by $\exp(tH)$, for each Hermitian $H$, is
\[
             -\Tr\big(H\,\E_s(D_{A_s}+D_{A_s^{-1}})\big)=0 .
\]
This follows by differentiating the log determinant and using
$2A(I+A^*A)^{-1}A^*=I-D_{A^{-1}}$. Inverse symmetry holds also
in the closure, so the mean vanishes there at the minimum. Approximate
that tuple within the orbit and apply the same basis change to all other
labels. All rank errors are preserved.

Set $D(s)=D_{A_s}$ and $E=\E_s\ell(A_s)^2$. In a triangle replace
the last matrix by the inverse product of the first two, a change of
rank fraction at most $\kappa$. In \eqref{bach} the two affected
pairings cost at most $4\kappa$ each by \eqref{continuous}, also applied
to inverses. The squared norm costs at most $8\kappa/3$ with its
coefficient. Average over the triples and divide by three. Each
positive label occurs uniformly in each position, since the fibers of
$(p,q)\mapsto prq$ all have equal size. The mean square there equals
$E$ by inversion. Lemma~\ref{link}, applied coordinatewise in the
real Hilbert space of Hermitian matrices, now gives
\[
 \tfrac13 E-\tfrac{11}3\kappa\le\langle D,MD\rangle
       \le\tfrac14 E+\kappa^2,\qquad E\le56\kappa .
\]
For a \emph{fixed} $p\in P$, left multiplication permutes $S$.
Compare $A_p$ to $A_{[ps]}A_s^{-1}$ using \eqref{average}, then
use \eqref{prod} and average over $s$. For $r$ use independent uniform
$p,q\in P$ and compare to $A_p^{-1}A_{[prq]}A_q^{-1}$. We obtain
\begin{align*}
 \ell(A_p)&\le 3\sqrt\kappa+2\sqrt{2E}\le 40\sqrt\kappa,\\
 \ell(A_r)&\le 3\sqrt\kappa+3\sqrt{2\cdot40^2\kappa+E}\le300\sqrt\kappa .
\end{align*}
The word on the right in \eqref{word} uses at most 20 such factors
or their inverses. Thus $\ell(T_g)\le(3+20\sqrt{20}\cdot300)\sqrt\kappa$
for every $g$. This step avoids a factor depending on the number of
generators.

\subsection{Recovering a strategy}
Replace $T_g$ by an involution $L_g$ by retaining its action on
$\ker(T_g^2-I)$, which is invariant, and using identity on a complement.
This costs rank fraction at most $\kappa$. Now $\ell(L_g)\le10^5\sqrt\kappa$
and every original group relation has error at most $6\kappa$ since
each uses at most five occurrences. Write $L_g=U_g|L_g|$ in polar form.
The unitary of the inverse is $U_g^*$, so $U_g=U_g^*$.
Also $U_g|L_g|U_g=|L_g|^{-1}$. Hence $U_g|L_g|^t$ for $0\le t\le1$
is a path of involutions, along which the multiplicities of both signs
are constant by continuity of trace. By \eqref{mark}, with $J=U_{j_0}$,
\[
                      P_-=(I-J)/2,\qquad \tau P_->1/4 .
\]

To transfer products, replace the singular values of each $L_g$ outside
$[1/2,2]$ by one in its polar decomposition, giving $B_g$. There
$|(s^2-1)/(s^2+1)|\ge3/5$, so $\rho(B_g-L_g)\le3\cdot10^{10}\kappa$.
Inside the interval $|s-1|\le2|(s^2-1)/(s^2+1)|$, so
$\|B_g-U_g\|_2\le2\cdot10^5\sqrt\kappa$.
Each relation at the $B_g$ has operator norm error at most 16 and rank
fraction error at most $2\cdot10^{11}\kappa$. Replacing at most five
factors, with at most two other factors of norm at most two in each
term, gives $2$-norm error at the $U_g$ bounded by
\[
  16\sqrt{2\cdot10^{11}\kappa}+5\cdot4\cdot2\cdot10^5\sqrt\kappa
                   \le u,\qquad u=10^{-6}.
\]

Share the vector with coefficients $(P_-)_{ab}/\sqrt{\Tr P_-}$ in the
product basis. Bob measures the transpose of the requested reflection.
For an equation with reflections $X,Y,Z$ in order, Alice takes $Y'$ to
be the sign of $(Y+XYX)/2$, using $+1$ at zero. It commutes with $X$,
and $\|Y-Y'\|_2\le\|XY-YX\|_2\le u$. Indeed the sign minimizes distance
from the midpoint among reflections, by diagonalizing the midpoint and
maximizing the trace pairing. Alice jointly measures
$X,Y',(-1)^bXY'$, giving a satisfying assignment.
For each Alice observable $A$ and corresponding pre-transpose Bob
observable $U$,
\[
                       \|AP_- - P_- U\|_2\le3u .
\]
For the first two use $\|[P_-,U]\|_2\le u/2$. For the third, right
multiply $XYZ-J^b$ by $Z$ and left multiply by $P_-$. This compares
$P_-XY$ with $(-1)^bP_-Z$ at cost $u$. Commuting $P_-$ through $XY$
costs at most $u$, and changing $Y$ to $Y'$ costs at most $u$.
The disagreement probability is
$\|AP_- - P_-U\|_2^2/(4\tau P_-)\le9u^2$, by applying the difference
of the two local observables to the shared vector. This beats $0.9135$
on every question pair. It excludes a nonhalting input and completes
the proof of Proposition~\ref{table}.

\section{One system for the whole sequence}\label{program}
A polynomial system below is a finite list of equalities in
noncommuting matrices with integer coefficients. In order $N$ its
defect $\delta$ is the maximum \emph{unnormalized} rank of a difference
between the two sides. All matrices in the construction are complex.

\begin{proposition}\label{matrix}
One can compute a system with an output variable $T$, integers $R\ge2$
and $C>0$, and times $h_i$ as in Theorem~\ref{main}, such that, writing
\[
       \beta=\frac{2^{-8}}{R}\sum_{i\in\halt}(16R)^{-h_i},
\]
every assignment satisfies $\rk T\le\beta N+C\delta$. There are
assignments with $\delta/N\to0$ and $\rk T/N\to\beta$ in which $T$ is
a diagonal idempotent.
\end{proposition}

The computation below prints the tables, without deciding whether they
have solutions. Level $h$ contains a space for each site and time of
the computation through step $h$. If a table is printed at that step,
an idempotent can select a subspace on which to solve it. A second
family of maps transfers a fraction of the selected dimension back
towards level zero. Only this last dimension is measured.

\subsection{A finite local program}
Take a deterministic program printing the successive tables of
Proposition~\ref{table} on a binary track over $\N^3$. At a single
marked tick $h_i$ the ones are exactly the triples of the $i$th table.
The output signal is at the origin, is off at all other ticks and
starts off. Erase each list before writing the next. Wait if necessary
so that every label is at most $h_i$. All times are computable and
strictly increasing because table production always terminates.

For precision about locality, a head runs a one-tape computation on an
axis and stores the list there, including a copy for erasure. To write
a triple, extend a marked path from the origin in three successive
coordinate directions. On a separate track record predecessor and
successor directions, with an endpoint marker. Each extension can
shuttle back to the axis, consume one unary step of a coordinate and
follow the marked path out again. After writing, erase the path on
return. Zero lengths require no step. Stationary head moves are allowed.
All work takes finitely many ticks for each list.

Use the corresponding synchronous local rule. A symbol records the
tracks and, where present, the head state. A site updates from itself
and its six spatial neighbors, with an exterior symbol off the octant.
A destination reads the incoming move from the old head symbol.
Boundary information needed by a head can be read in a stationary
step and stored in its state before moving. Assign arbitrary outputs to
inconsistent neighborhoods. Initially only the origin has a head, and
a headless blank neighborhood stays blank even beside an exterior wall.
Through time $h$ the calculation in $[0,h]^3$ with exterior symbols is
exact. Before the last update no head can have reached a coordinate
$h$, and only a head can inspect the wall or write data. In particular
the local rule can ignore exterior neighbors when receiving a move.
All boxes below are integral.

\subsection{Counters and dimensions}
For a map $A$ on a subspace $U$, saying that it lands in $V$ at cost
$b$ means that its composite with the quotient by $V$ has rank at most
$b$. Projecting along any complement of $V$ then changes $A|_U$ by
rank at most $b$. For an intersection of kernels one can sum the costs
of the individual kernel conditions. We use repeatedly that rank is
subadditive, cannot increase on either side of a product, and bounds
the change in rank under addition. In particular a substitution into a
polynomial costs at most the sum of the changes in rank over occurrences
in its expanded words.

Index eight commuting counter variables $C_j$ by
$x_i,y_i$ for $0\le i\le3$. Brackets now denote additive commutators.
For each linear expression $B$ to be tested for zero take fresh
variables $Z(B),Z'(B)$ with
\begin{equation}\label{test}
 Z^2=Z,\qquad BZ=ZB=0,\qquad Z'B=I-Z .
\end{equation}
Use $Z_j=Z(C_j)$ and require $[C_k,Z_j]=0$ for all $j,k$.
For each $j$ take maps $D_{js},B_{js}$ for $s=1,2$. Suppressing $j$
on the maps and putting $P=I-Z_j$, impose
\begin{equation}\label{counter}
\begin{aligned}
 B_sD_t&=\ind_{s=t}P,&D_1B_1+D_2B_2&=I,\\
 D_s&=D_sP,&B_s&=PB_s,\\
 [C_k,D_s]&=-\ind_{k=j}D_s,&[C_k,B_s]&=\ind_{k=j}B_s .
\end{aligned}
\end{equation}

\begin{lemma}\label{dimensions}
For $a\in\N^8$ let $V_a=\bigcap_j\ker(C_j-a_jI)$. Then
\[
               \big|\dim V_a-2^{-8-\sum_j a_j}N\big|\le200\delta .
\]
On $V_a$ each test of an affine counter expression is its intended
scalar, up to rank $\delta$.
\end{lemma}
\begin{proof}
The last assertion uses $Z'B=I-Z$ at a zero and $ZB=0$ elsewhere.
For a subset $D$ of counter indices put $U=\bigcap_{k\in D}\ker C_k$
and take $j\notin D$. With $U'=U\cap\ker C_j$ we have
\[
        \big|\dim PU-(\dim U-\dim U')\big|\le\delta.
\]
Indeed $P$ has rank at most $\delta$ on $U'$ and $C_j=C_jZ_j$ on
$U\cap\ker P$ has rank at most $\delta$ there.

Write $D_*=(D_1,D_2)$ and $B_*=(B_1,B_2)^{\mathsf T}$ in block notation
(the column has entries $B_s$ without transposing the maps).
On $U^2$, $D_*$ lands in $U$ at cost $16\delta$ by the commutators.
Its rank there is at least $2\dim PU-4\delta$ by $B_*D_*$.
In the other direction, on $U$ the map $B_*$ lands in $U^2$ at cost
$16\delta$, and $D_*|_{U^2}$ has rank at most $2\dim PU+2\delta$
by $D_s=D_sP$. Using $D_*B_*$ gives
$|\dim U-2\dim PU|\le20\delta$. Thus
$|\dim U'-\frac12\dim U|\le11\delta$. Iterate from the empty subset.

Between $V_{a+e_j}^2$ and $V_a$ the same row and column land in their
targets at cost $16\delta$ each by the commutators, with $e_j$ the unit
vector. On the first space $P$ acts on each component as identity up
to rank $\delta$, since $a_j+1\ne0$ in $\C$. The two compositions
therefore give $|2\dim V_{a+e_j}-\dim V_a|\le22\delta$. Each step halves
the preceding error and adds at most $11\delta$, proving the stated
uniform bound. There is no assumption that the eigenspaces span.
\end{proof}

\subsection{The grid equations}\label{grid}
At level $h\ge0$ the address of a cell $u=(t,a,b,c)\in[0,h]^4$ is
\[
        x_i=u_i,\qquad y_i=h-u_i,\qquad 0\le i\le3 .
\]
Write $V(h,u)$ for its space in Lemma~\ref{dimensions}. The base is
$D_h=V(h,(h,0,0,0))$, of dimension $n_h$ within $200\delta$ of
$2^{-8}16^{-h}N$. Use the mask
\[
 M=\prod_{i=1}^3 Z(C_{x_i}+C_{y_i}-C_{x_0}-C_{y_0}).
\]
All mask products are in a fixed order. Also test $C_{x_i}-C_{x_j}$
and $C_{x_i}-I$ for spatial indices. Negation means replacing a test
by its complement. A condition at specified cells means left
multiplication of the equation difference by $M$ and the indicated
tests. A \emph{cell variable} $A$ is required to satisfy
$A=MAM$ and $[C_j,A]=0$ for all $j$.

Put $s_i=e_{x_i}-e_{y_i}$. Introduce shifts subject to
\begin{equation}\label{shifts}
\begin{aligned}
 [C_j,S_i^\pm]&=\pm(s_i)_j S_i^\pm,&
 [S_i^\sigma,S_k^\tau]&=0\quad(i\ne k),\\
 S_i^-S_i^+&=I-Z_{y_i},& S_i^+S_i^-&=I-Z_{x_i},\\
 S_i^+Z_{y_i}&=0,& S_i^-Z_{x_i}&=0 .
\end{aligned}
\end{equation}
Read a forward neighbor of $A$ by $S_i^- A S_i^+$, a backward neighbor
by $S_i^+ A S_i^-$. A forbidden read is intended to be zero.

\topic{Symbols}
Take one cell variable $L_s$ for each ordinary symbol of the program.
At $t=0$ prescribe the initial indicators using $Z_{x_0}$ and the
spatial origin mask $\prod_{i=1}^3 Z_{x_i}$ and its complement.
At $t<h$, tested by $I-Z_{y_0}$, equate the forward time read of
$L_s$ to the local transition polynomial. This is the sum over
neighborhoods producing $s$ of the ordered product of the seven
indicators. Use the current site's variables and the six spatial
reads. The exterior indicator for each neighbor is one minus the sum
of all its ordinary indicators. Let $F$ and $O$ denote the sums of
variables with data bit one and output signal one, respectively.

\topic{Table entries}
Use an idempotent cell variable $E$ commuting with all shifts. For
$1\le i\le3$ take cell variables $G_i,H_i$ commuting with both shifts
in every direction other than $i$, including time. Require
\[
 G_i=EG_iE,\qquad H_i=EH_iE,\qquad G_iH_i=H_iG_i=E .
\]
Set $G_i=G_j$ where $x_i=x_j$, $G_i=E$ where $x_i=0$, and $G_i=-E$
where $x_i=1$. Finally impose, at $t=h$ by $Z_{y_0}$,
\begin{equation}\label{flag}
                          F(G_1G_2-G_3)=0 .
\end{equation}
The selected subspace can be zero on a whole level. None of these
lists of polynomial equations is indexed by $h$.

\section{Errors on a grid}\label{reading}
We give quantitative bounds so that the eventual graph multiplicities
can be computed. Fix an integer $l\ge2$ larger than the alphabet size
and than the number of factor occurrences in each expanded local
identity of Section~\ref{grid}, including masks, shifts and tests.
Count scalar terms as length one. Include also the transition
polynomials in the seven sets of indicator variables after expanding
exterior indicators. This choice precedes the discount $R$. For a
level $h$ put
\[
               q_h=10^5 l(h+1)\delta,\qquad
               b'_h=100(h+1)l^{h+1}q_h .
\]

\begin{lemma}\label{transport}
Each cell variable has a reading on $D_h$ at each cell. At the base
it is the restriction followed by a projection back to $D_h$. The
local identities on their indicated cells hold on these readings with
rank error at most $q_h$, interpreting each neighbor by its own reading
and each forbidden read by zero. Commutation with a shift gives agreement
of readings across its edges with the same error.
\end{lemma}
\begin{proof}
Fix projections onto the cell spaces. A shift along an allowed edge
lands in its target at cost $8\delta$ by \eqref{shifts}. A cell
variable lands back in its own space at the same cost. Project each
restriction accordingly. A forbidden shift has rank at most $2\delta$
on its source by the boundary equation and Lemma~\ref{dimensions}.
The projected maps on opposite edges compose to identity with error
at most $18\delta$. Around a square the two projected paths differ by
rank at most $33\delta$ by replacing four factors and using one
commutator.

Let $J_u$ be the product along the coordinate-ordered path from the
base to $u$ and $K_u$ the reverse path with opposite shifts. Use
identities at the base. Either composition differs from identity by
rank at most $72h\delta$, by at most $4h$ cancellations. For an edge
$S:u\to v$ of projected maps,
\[
         \rk(SJ_u-J_v),\quad \rk(K_v S-K_u)
                     \ \le\ (132h+18)\delta .
\]
Commute the added step past at most $4h$ steps of other directions,
then cancel at most one inverse pair. The paths remain in the box
since each coordinate stays within its own interval.

Read a projected $A_u$ by $K_u A_u J_u$. To check an identity first
restrict its words from right to left, replacing each step or cell
variable by the projected map and each test by its scalar. This costs
at most $8\delta$ per factor. If a step is forbidden, stop at the first
such step and bound the whole word by the cost already incurred plus
$2\delta$. For the remaining words multiply at the ends by $K$ and $J$
of the target and source. Insert $J_u K_u$ between successive factors
at cost $72h\delta$ each. An allowed edge now reads as identity at
cost at most $(204h+18)\delta$, using the edge estimate and $K_vJ_v$.
An identity factor costs at most $72h\delta$ to read. Thus the imposed
defect and all substitutions cost at most
$(1+500l(h+1))\delta\le q_h$. For a commutation equation the two
words end at the same neighboring cell, giving precisely the asserted
agreement. The argument needs no bound on any operator norm.
\end{proof}

Write $E_h,O_h$ for readings at the base and put $b_h=1$ if
$h=h_i$ with $i\in\halt$, and $b_h=0$ otherwise. The $b_h$ occur in
the analysis only.

\begin{lemma}\label{corner}
At every level,
\[
          \rk(EO|_{D_h})\le b_h n_h+10^{40}b'_h .
\]
\end{lemma}
\begin{proof}
Let $e_t$ be the largest rank difference of a symbol reading at time
$t$ from its correct scalar times identity. Lemma~\ref{transport}
and telescoping give $e_0\le q_h$, $e_{t+1}\le q_h+l e_t$.
Thus $e_h\le2l^h q_h$ and each final flag or signal has error at most
$2l^{h+1}q_h$. In particular if $h$ is no output time the rank of
$O|_{D_h}$ is at most $2l^{h+1}q_h+8l\delta$, allowing for projection.
For $b_h=1$ the claimed bound is immediate.

Suppose $h=h_i$ with $i\notin\halt$. At any cell $E$ reads within
$4h q_h$ of $E_h$. For each label $a$ take $W_a$ and $V_a'$ to be
readings of $G_1,H_1$ at time $h$ and spatial position $(a,0,0)$.
Two readings of $G_i$ with the same $i$th coordinate differ by at
most $4h q_h$, and likewise for $H_i$. For $G_i$ with $i\ne1$, move
to a cell with both coordinates $1$ and $i$ equal to $a$, apply the
equality there, and move back in the other directions. This compares
its reading to $W_a$ at cost at most $(8h+1)q_h$. No comparison of
inverse variables between different axes is needed.

Consequently $E_h^2=E_h$, the support relations for $W_a,V_a'$ in
$E_h$, their two inverse relations with unit $E_h$, the prescriptions
$W_0=E_h,W_1=-E_h$, and every printed product hold within $b'_h$.
Indeed a product uses three comparisons, \eqref{flag} at its own cell
and one flag substitution at cost $2l^{h+1}q_h$. Each other equality
uses at most four comparisons and one local identity. The bound is
per equation, independent of the number of products.

For any matrix $B$ one can correct it to an idempotent at rank cost
$\rk(B^2-B)$ by keeping its action on the invariant kernel of $B^2-B$
and taking zero on a complement. Correct $E_h$ this way to $P$.
Compress $W_a,V_a'$ to $\im P$ by multiplying by $P$ on both sides.
As maps extended by zero on $\ker P$ they change by at most $3b'_h$
each, by support. For $W_0,W_1$ use $P,-P$ directly at cost at most
$2b'_h$. The inverse defects inside $\im P$ are now at most $8b'_h$,
which bounds the nullity of each compressed $W_a$. Extend its
restriction on a complement of the kernel to an invertible map at
that cost. The two prescribed values require no change. Every printed
product then has rank error at most $(1+3\cdot11)b'_h$.
If $\rk P>34b'_h/\eps$, this contradicts Proposition~\ref{table}.
Thus $\rk E_h\le(1+34/\eps)b'_h$. Projecting $O|_{D_h}$ back to
$D_h$ and $E|_{D_h}$ back to $D_h$ costs at most $8(l+1)\delta$ in
the product. This proves the bound, also when the corrected corner
is zero.
\end{proof}

\section{Discounting the output}\label{reward}
Take $R=32l$. Add an idempotent cell variable $Y$ and require
\[
 Y=Z_{y_0} Z_{x_1}Z_{x_2}Z_{x_3}Y,\qquad
 Z_*=\prod_j Z_j,\qquad T=YZ_*,\qquad T^2=T ,
\]
where $Z_*$ abbreviates the indicated product. The mask selects the
bases of the levels. For $s=e_{x_0}+e_{y_1}+e_{y_2}+e_{y_3}$ add
$R$ pairs of maps $A_i,B_i$ with row partners $\widehat A_i,\widehat B_i$,
all fresh, and impose
\begin{equation}\label{inject}
\begin{aligned}
 A_i&=EOA_iY,& B_i&=YB_iY,\\
 \widehat A_i A_j+\widehat B_i B_j&=\ind_{i=j}Y,
       &&1\le i,j\le R,\\
 [C_k,A_i]&=0,&[C_k,B_i]&=s_k B_i .
\end{aligned}
\end{equation}
These are the last equations. The two rows of maps together send
$R$ copies of the chosen space at the base into the available space
there and the chosen space one level higher.

\subsection{The upper bound}
Let $d_h=\rk(Y|_{D_h})$, allowing the image to lie in the whole
ambient space. Restrict the middle line of \eqref{inject} as a block
matrix to $D_h^{\oplus R}$. Its rank is at least $Rd_h-R^2\delta$.
It factors through the two rows $(A_j)_j,(B_j)_j$. For the first row
replace $A_j$ by $EO A_jY$ at cost $\delta$ per entry. On $D_h$,
$A_jY$ lands back in $D_h$ at cost $16\delta$ by the two sets of
commutators. Thus the \emph{whole row} has rank at most
$\rk(EO|_{D_h})+17R\delta$, since all projected maps feed the same
restriction of $EO$. Similarly $B_jY$ lands in $D_{h+1}$ at cost
$16\delta$, giving a row bound $d_{h+1}+17R\delta$. By
Lemmas~\ref{dimensions} and \ref{corner},
\begin{align}
 Rd_h&\le 2^{-8}16^{-h}N b_h+d_{h+1}
                 +K(h+1)^2l^h\delta,\label{discount}\\
 K&=10^{48}l^2+200+R^2+34R .\notag
\end{align}
Here $10^{40}b'_h=10^{47}l^2(h+1)^2l^h\delta$.
Also $Z_*$ lands in $D_0$ at cost at most $64\delta$, by commuting
each counter up to its own test and using $C_j Z_j=0$.
Thus $\rk T\le d_0+65\delta$. Divide \eqref{discount} by $R^{h+1}$
and sum. The terminal term vanishes since $d_h\le N$ and
$\sum_{h\ge0}(h+1)^2/32^h<2$. We get
\begin{equation}\label{control}
             \rk T\le\beta N+C\delta,\qquad C=65+2K .
\end{equation}
In particular the exponentially growing simulation errors enter with
a summable coefficient. The use of a single linear bound here will
permit a finite integer weight on every partition.

\subsection{Approaching the upper bound}
For a cutoff $L$, use a direct sum over \emph{all} $a\in[0,L]^8$,
with multiplicities
\[
      \dim V_a=M_L 2^{8L-\sum a_j},\qquad
      N=M_L(2^{L+1}-1)^8 .
\]
Take counters scalar on each summand, with exact zero tests and
reciprocals off the zeros. For a fixed counter value $r<L$, identify
two copies at $r+1$ with the summand at $r$, keeping the other
coordinates unchanged. Use the two inclusions for $D_s$ and their
partial inverses for $B_s$, zero at missing endpoints. Only the
range sum at $r=L$ fails in \eqref{counter}. The relative dimension
of that slice is $1/(2^{L+1}-1)$.

Identify all summands of each fixed total weight by common ordered
bases. A shift uses this identification if the target exists, and is
zero otherwise. Different directions commute because they change
disjoint pairs. The inverse equations can fail only at upper cutoff
slices. On the complete grids $0\le h\le L$ use the actual computation.
Use zero cell variables elsewhere. The incomplete grids with $h>L$
have total relative dimension bounded by
$\sum_{h>L}(h+1)^4 16^{-h}$, since at level $h$ the total weight of
each address is $4h$. Shifts preserve the four pair sums, so any
resulting local errors are restricted to those grids.

On complete grids with $b_h=1$ take $E=I$ throughout and use the exact
solution of the printed table in each spatial direction, according to
the corresponding coordinate. Use identity on unused indices and
take inverses for $H_i$. On all other complete grids take $E,G_i,H_i$
zero. Choose $M_L$ divisible by the finitely many required solution
dimensions and by $R^{L+1}$. Repeated direct sums then have the
required sizes. This is an existence argument for approximating
models and requires no effective knowledge of the $b_h$.

Set $d_{L+1}=0$ and work backwards by
\[
             R d_h=b_h M_L 2^{8L-4h}+d_{h+1}\qquad(0\le h\le L).
\]
These are integers by divisibility, and $0\le d_h\le M_L2^{8L-4h}$
by induction since the next base is sixteen times smaller. Choose
coordinate projections $Y$ of these ranks on the bases, zero elsewhere.
For each $h$ take a coordinate bijection from the $R$ copies of
$\im(Y|_{D_h})$ onto the direct sum of $\im(EO|_{D_h})$ and
$\im(Y|_{D_{h+1}})$, interpreting the last target at $h=L$ as zero.
Its blocks and the inverse blocks, extended by zero, give
\eqref{inject}. In each of the two target rows the summands for
different $h$ are disjoint. Take $T=YZ_*$. All defects divided by $N$
tend to zero and
\[
       \frac{\rk T}{N}=\frac{d_0}{N}
        =\frac{2^{8L}}{(2^{L+1}-1)^8R}
                       \sum_{h=0}^L b_h(16R)^{-h}\longrightarrow\beta .
\]
This proves Proposition~\ref{matrix}.

\section{From the output to a graph}\label{graph}
A sign is an involution, with no adjoint condition. A sign system
uses polynomial equations over $\Z[1/2]$ in signs. We include the
reversal of each equation, reversing each word and fixing coefficients
and letters. This convention matters because the encoding will impose
both orders of a compressed product.

\subsection{Four equal corners}
Use signs $Z_1,Z_2,X_1,X_2$ (new names here), with anticommutation
inside each pair $Z_i,X_i$ and commutation across pairs. Put
\[
  P_{\sigma}=\tfrac14(I+\sigma_1 Z_1)(I+\sigma_2 Z_2),\qquad
  P=P_{(+,+)},\qquad U=X_1 ,
\]
for $\sigma\in\{+1,-1\}^2$. Include explicitly
$P_\sigma P_\tau=\ind_{\sigma=\tau}P_\sigma$ and
$X_iP_\sigma X_i=P_{\sigma^{(i)}}$, where $\sigma^{(i)}$ flips bit $i$.
For each ordinary variable $A\ne T$ use a separate sign $S_A$.
Make the substitutions
\[
       A\mapsto P S_A U P,\qquad T\mapsto T_*=(I+S_T)/2,
                      \qquad I\mapsto P
\]
in the expanded ordinary equations, with the last substitution on
constant words. Impose $PT_*P=T_*$ and include reversals throughout.

\begin{lemma}\label{sign}
There is a computable $C_1$ such that in order $d$, with exact signs
and maximum rank error $\eta$ in the sign equations,
\[
                          \rk T_*\le(\beta/4)d+C_1\eta .
\]
There are sign assignments with $\eta/d\to0$ and $\rk T_*/d\to\beta/4$.
\end{lemma}
\begin{proof}
The $P_\sigma$ sum identically to $I$. The block column of the four
$P_\sigma$ times their block row has rank at most $d$ and differs from
$\diag(P_\sigma)$ by rank at most $16\eta$. Conjugating by at most two
swaps shows the four ranks differ by at most $2\eta$. In particular
$\rk P\le d/4+6\eta$. Correct $P$ to an idempotent $P'$ on the kernel
of its defect, changing rank by at most $\eta$. On $\im P'$ use
$P'S_A U P'$ and $P'T_*P'$, with identity $P'$, all extended by zero
on $\ker P'$. These change the substituted matrices by rank at most
$3\eta$ apiece, using the support equation for $T_*$. If $p$ is one
plus the largest number of occurrences in an expanded ordinary
equation, counting constant terms once, the new defect is at most
$(1+3p)\eta$. Apply \eqref{control} in this corner, trivially also for
a zero corner. Since $\beta\le1$, $C_1=10+C(1+3p)$ suffices.

Conversely use the approximating models of Proposition~\ref{matrix}
and four copies of the space, with the two binary sign diagonals and
bit flips ordered so $P$ selects the first block and $U$ interchanges
the first two. Take $T_*$ equal to the given diagonal $T$ there and
zero elsewhere, and $S_T=2T_*-I$. For each other given $A$ use
\[
 L_A=\begin{pmatrix}0&A\\ A^{\mathsf T}&0\end{pmatrix},\qquad
 S_A=\begin{pmatrix}L_A&I\\ I-L_A^2&-L_A\end{pmatrix}.
\]
Block multiplication gives $S_A^2=I$. The first block of $PS_AUP$
is $A$, and that of the reversed expression is $A^{\mathsf T}$,
since the sign diagonals commute. All other blocks of both expressions
vanish. Reversing a whole substituted equation therefore gives its
transpose in the first block, including the output because $T$ is
diagonal. This proves both assertions about the limit.
\end{proof}

\subsection{A penalty for incomplete partitions}
An event presentation consists of idempotents, lists of distinct events
summing to identity with pairwise products zero in both orders, and
conflicts between distinct events requiring the same zero products.
Every event belongs to some list. By Ganz's encoding
\cite[Theorem 9.1]{ganz}, we can form such a presentation with a
binary list for each sign. In every unital $\Q$-algebra solution, twice
the positive event minus the identity recovers that sign and satisfies
the sign system. Conversely a sign solution lifts to an event solution
in a fixed matrix amplification, repeating each original positive part
diagonally. Write $e$ for the positive event for $S_T$.

A packing of a graph assigns complex idempotents of any ranks in one
dimension $d>0$, with products zero in both orders on edges. Write
$s(J)$ for the supremum of the sum of ranks divided by $d$, and $u(J)$
for the infimum of $d/r$ over packings of common positive rank $r$.
First form the graph of events with edges for conflicts and all distinct
pairs in a common list. For a packing $(P_v)$ of this graph put
\[
                 D=\sum_{\text{lists }B}\left(d-\sum_{v\in B}\rk P_v\right).
\]
Each summand is $\rk(I-\sum_{v\in B}P_v)$ because the summands are
mutually annihilating idempotents.

We adapt \cite[Lemmas 12.1 and 12.2]{ganz} to the one-sided estimate.
Recover each sign by $2P_+-I$, an exact involution even for an incomplete
list. In the free unital associative rational algebra in the event
names, let $\mathcal I$ be the two-sided ideal generated by idempotence
errors, ordered edge products and list sum errors. Every substituted
sign residual belongs to $\mathcal I$ by applying the encoding to the
quotient algebra. Thus it is a finite sum of terms $L g R$ with $g$
one of these generators. Find such expressions by enumeration of
rational polynomials and word coefficient comparison. This terminates
by ideal membership. Taking $c$ at least one and at least the largest
number of terms found, each residual has rank at most $cD$. Hence
\begin{equation}\label{penalty}
                       \rk P_e\le (\beta/4)d+C_1 c D .
\end{equation}
This argument needs the algebra assertion of the encoding even though
the final bound concerns only complex matrices.

For the converse take the product of the matrix algebras in the
approximating sequence of Lemma~\ref{sign}, modulo the ideal of
sequences of normalized rank tending to zero. The signs there solve
the equations exactly. Lift them by the encoding. Choosing sequence
representatives for the finitely many entries in the amplification
gives event matrices of order $d$ with all errors of rank $o(d)$,
since block rank is bounded by the sum of the block ranks and the
amplification is fixed. The distinguished rank fraction tends to
$\beta/4$ by diagonal repetition.

Correct each event to an idempotent at cost $o(d)$ as before.
Write it as $U_v V_v$ with $V_v U_v=I$ on its rank space, by taking a
basis of its image. Each $V_w U_v$ for an edge has rank $o(d)$, by
multiplying the corresponding idempotent product on the left by $V_w$
and on the right by $U_v$. In the rank space at $v$ take the intersection
of the kernels of all these maps, of codimension $o(d)$ since the
graph is fixed. Let $J_v$ be the inclusion and $K_v$ a left inverse.
Then $U_v J_v K_v V_v$ are idempotents annihilating one another on
all edges. Each loses only $o(d)$ rank and differs from its predecessor
by rank $o(d)$, so $D=o(d)$ and the distinguished limit is unchanged.

Take the integer $M=C_1 c+1$ and write $p_0$ for the number of lists.
Replace each event by $M$ vertices per occurrence in a list, adding
one extra copy of $e$. Make copies independent and replace every edge
by all edges between the two sets of copies. Call the result $J$ and
let $n=|V(J)|$. In any packing choose a largest-rank copy of each
event. These form a packing on the events, so by \eqref{penalty} the
total rank on $J$ is at most
\[
                 M(p_0d-D)+(\beta/4)d+C_1cD\le(Mp_0+\beta/4)d .
\]
Conversely repeat the corrected events on every copy. We conclude that
\begin{equation}\label{packing}
                         s(J)=Mp_0+\beta/4 .
\end{equation}

\subsection{Equal ranks and the field}
For a graph $H$, $\hf(\overline H;\C)=u(H)$.
Indeed a common-rank packing $U_iV_i$ with $V_iU_i=I_r$ gives the
fitting matrix $(V_iU_j)_{ij}$ of rank at most $d$. Conversely factor
a fitting matrix through its rank space and take the block maps in
the opposite order to get the idempotents. The same argument works
over any field \cite[Lemma 8.1]{ganz}.

Make a clique of $n$ anchors and add positions $(i,l)$ for $i\in V(J)$
and $1\le l\le n$. Join each position to all anchors except $l$.
Each layer $l$ induces $J$, and positions in different layers are
adjacent exactly when their first indices differ. Denote this graph
by $J^\sharp$ and set $W=\overline{J^\sharp}$. The layer identity
\cite[Theorem 8.2]{ganz} gives
\begin{equation}\label{raw}
                \hf(W;\C)=u(J^\sharp)=2n-s(J)=2n-Mp_0-\beta/4 .
\end{equation}

For any finite graph, a fitting matrix of rank at most $d$ at size $r$
is specified by rational polynomial conditions, using minors or a
factorization. Existence over a characteristic-zero field implies
existence over $\overline{\Q}$ by the weak Nullstellensatz, hence over
$\C$. Conversely a complex solution gives one over a number field.
Represent each entry by its multiplication matrix on a rational basis
of that field. The factorization dimension and block size are both
multiplied by the field degree, so the same cost bound holds over $\Q$
and then over any characteristic-zero field. Passing to infima gives
the claimed field independence.

\subsection{An integer capacity}
For completeness we implement Ganz's padding \cite[Proposition 13.3]{ganz}.
Write $v=|V(W)|$, let $I_m$ here denote the edgeless graph on $m=24v$
vertices and take
\[
                       G=(W\sqcup 10v\, C_5)\vee I_m .
\]
The multiple denotes disjoint copies and the join adds all cross edges.
The fractional Haemers bound adds on disjoint unions by block
diagonality and takes the maximum on joins. For the latter, restrict
to either side for the lower bound, and for the upper bound put the
two factorizations in the same space of the larger dimension. In both
rules take direct sums of copies to equalize block sizes.

The pentagon has fractional Haemers bound $5/2$
\cite[Proposition 4]{bc}. Indeed its complement is also a pentagon.
For an equal-rank packing of this cycle in dimension $d$, the two
neighbors of a vertex have images inside a common kernel of dimension
$d-r$. Their intersection has dimension at least $3r-d$. Thus images
two steps apart have distance at most $d-2r$ in the metric
$r-\dim(U\cap V)$, whose triangle inequality follows by intersecting
inside the middle space. Two such steps reach an adjacent vertex,
whose image has zero intersection with the starting image. Hence
$r\le2(d-2r)$. Coordinate projections onto the pairs $\{i,i+2\}$
modulo five give equality. It follows that
\[
           \hf(G;k)=\hf(W;k)+25v,\qquad A=2n-Mp_0+25v .
\]

In the handle definition of $\vartheta$, unit vectors at nonadjacent
distinct vertices are orthogonal, and the cost of a unit handle is
the largest reciprocal squared inner product with a vertex vector.
The infimum is $\vartheta$. The pentagon admits cost $\sqrt5$ by
taking height $5^{-1/4}$ above the plane, equally spaced circular
coordinates of radius $\sqrt{1-1/\sqrt5}$, and vertical handle.
Indeed a nonedge gives planar angle $4\pi/5$. An orthonormal basis
with uniform handle gives cost $v$ for $W$. Available costs add as
upper bounds on disjoint unions by orthogonal sums and weighting
handles by square roots of the respective cost proportions. On joins
one may identify the handle directions, keeping their complements
separate. Thus $v+10v\sqrt5<24v$ gives a handle of cost $m$ for $G$.

In the strong power $G^{\boxtimes j}$ distinct words are adjacent if
in each coordinate they agree or are adjacent. Tensoring the vectors
and handle bounds the independence number by $m^j$ by Bessel's
inequality, while $I_m$ supplies $m^j$ independent words. Consequently
the supremum of the $j$th roots, the Shannon capacity, equals $m$, as
do the independence and Lov\'asz numbers. Together with \eqref{raw}
this proves Theorem~\ref{main}. The construction concerns characteristic
zero. It gives no noncomputability conclusion for Shannon capacity
or for the fractional Haemers bound in positive characteristic.

\section*{Provenance and verification}
Developed and written with OpenAI Codex under Mack Grenfell's direction.
There has been no human mathematical review or peer review. The
accompanying exact checks concern finite examples of the dimension
recursion and the four-block sign construction. They do not verify
the reductions or the external theorems.

\end{document}